\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=26mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact local minima for the size-eleven ideal Prouhet-Tarry-Escott constant},pdfsubject={Preprint, version 2}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\title{Exact local minima for the size-eleven ideal Prouhet--Tarry--Escott constant}
\author{Tae Coshida\\[-1pt]{\small Independent research project lead (PI)}\\[-1pt]{\small ORCID: \href{https://orcid.org/0009-0005-8592-8389}{0009-0005-8592-8389}}}
\date{Version 2. Preprint, 28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For two multisets of eleven $p$-adic integers with equal power sums
of orders one through ten, let $C\ne0$ be the difference of their
monic root polynomials. The minimum of $v_p(C)$ at
$p=2,3,5,7,11,13,17,19$ is respectively $11,6,3,2,1,1,1,1$.
We prove the first two bounds by counting roots in residue classes
and certify sharpness by Hensel lifting. For a nonzero integer $C$,
the product of the eight indicated prime powers divides $C$ if and
only if some monic polynomial $F$ of degree eleven with eleven distinct integer roots has the following property. The polynomial $F-C$
has eleven distinct roots over each of the eight $p$-adic fields and
over the reals, yet has no rational root.
\end{abstract}

\section{Introduction}
For a multiset $A$ of cardinality eleven write
$F_A(X)=\prod_{a\in A}(X-a)$. In characteristic zero Newton's identities
identify equality of the first ten power sums with $F_A-F_B=C$
constant. Repeated elements are allowed. No symmetry or primitivity is
assumed. For integer solutions, the size-eleven divisor of Coppersmith,
Mossinghoff, Scheinerman and VanderKam \cite[Table 1]{cmsv} has
exponents $8,4$ at $2,3$. The other six exponents agree with ours.
For related results see Caley \cite{caley}, Filaseta and Markovich
\cite{fm} (sizes eight and nine), and Bera and Nair \cite{bn}
(sizes ten and twelve, per the abstract).
Niedbala Giraudin \cite[Theorems 9.7, 10.1]{ng} proves and attains
the dyadic minimum eleven under symmetry. That example still applies
here. We show that dropping symmetry cannot lower the minimum.
Integer existence remains open \cite[Section 6, Question 3]{mossinghoff2026}.

\begin{theorem}\label{main}
Let $L_p$ be the minimum of $v_p(F_A-F_B)$ over eleven-element
multisets $A,B$ in $\Z_p$ with $F_A-F_B$ a nonzero constant. Then
\[
\begin{array}{c|rrrrrrrr}
p&2&3&5&7&11&13&17&19\\ \hline
L_p&11&6&3&2&1&1&1&1
\end{array}.
\]
In particular, for integer multisets satisfying the same hypotheses,
\[
  M=2^{11}3^6 5^3 7^2\cdot11\cdot13\cdot17\cdot19
  =422378820864000
\]
divides $C$. This necessary divisor is $72$ times the corresponding
divisor in \cite[Table 1]{cmsv}. We make no claim about a global gcd.
\end{theorem}

\section{Lower bounds from residue classes}
Write $\nu=v_p(C)$ with $v_p(p)=1$. Depth zero denotes $\Z_p$, of
occupancy eleven on each side. Count roots with multiplicity at every depth.

\begin{lemma}\label{ball}
Suppose a ball $x+p^d\Z_p$ has common positive occupancy $m$ in $A,B$,
and its ancestors have equal occupancies. Let $e$ be the sum of the
occupancies along the chain at depths $1,\ldots,d$. Then $e\le \nu
=v_p(C)$. If $e<\nu$, all child occupancies match. If $e=\nu$, the two
split monic reductions for roots inside the ball differ by a nonzero
constant.
\end{lemma}
\begin{proof}
Substitute $X=x+p^d S$. For $A$ the extracted exponent is
$\sum_{a\in A}\min(d,v_p(x-a))$, where $v_p(0)=+\infty$.
This counts precisely the stated chain, including the empty sum at depth zero. Each root inside contributes a factor $p^d$.
Outside roots contribute $p^{v_p(x-a)}$. Counting these powers depth
by depth gives the same exponent $e$ for $B$, so
$p^e(fU-gW)=C$, with $f,g$ monic split of degree $m$, and $U,W$
reducing to nonzero constants. Integrality gives $e\le\nu$.
Reduction modulo $p$ and comparison
of leading coefficients gives $\bar U=\bar W$. Therefore the
reductions of $f,g$ agree if $e<\nu$ and differ by a nonzero constant
if $e=\nu$. In the first case unique factorization matches all child counts.
In the second case we call the node terminal.
\end{proof}
\begin{lemma}\label{degree}
The size of a terminal node is $cp^t$ for $1\le c\le p-1$ and $t\ge0$.
\end{lemma}
\begin{proof}
The split reductions have disjoint supports and equal derivatives.
If the common derivative is nonzero, the product of the factors for
all distinct roots of both polynomials, with multiplicities decreased
by one, divides it. Since there are at most $p$ such roots, its degree
is at least $2m-p$ and at most $m-1$. Hence $m\le p-1$. Otherwise
both polynomials are $p$-th powers of split polynomials still differing
by a nonzero constant. Iterate.
\end{proof}
For $p=3$, the root node of size eleven is not terminal. A first-level
ball has occupancy $m\ge4$. If $m\ge6$, Lemma~\ref{ball} gives the
required bound. Otherwise $m=4$ or $5$ is not terminal. If $\nu\le5$,
every positive child must have size at most one, yet three children
cannot account for $m\ge4$. Thus $\nu\ge6$. For $p=5,7$, eleven is
again not a terminal size and the first-level bound
$\lceil11/p\rceil$ gives $3,2$ respectively, in accord with earlier
integer bounds \cite[Proposition 2.1]{cmsv}.

\begin{lemma}\label{mod4}
At $p=2$ no terminal node has size at least eight. A terminal node
of size four requires odd occupancy of its immediate sibling.
\end{lemma}
\begin{proof}
By Lemma~\ref{degree}, a terminal size $m\ge4$ is a power of two,
so $m=4$ or $8$ here. Its depth is positive since eleven is not a power of two.
The two split reductions have disjoint supports, so after interchanging
labels if needed, all inside roots of $f$ are even and those of $g$
odd. Modulo four,
\[
 f=S^m-aS^{m-1},\qquad
 g=(S-1)^m-b(S-1)^{m-1},\qquad a,b\equiv0\pmod2 .
\]
Write $\ell$ for the parity of the common occupancy of the sibling.
The sibling count agrees by subtraction from the parent count.
For an outside root $z$ the slope-to-intercept ratio $2^d/(x-z)$
modulo four is $2$ if the root lies in that sibling and zero otherwise.
Consequently $U=u(1+2\ell S)$, $W=w(1+2\ell S)$ modulo four for odd
units $u,w$. The identity in Lemma~\ref{ball} implies
$uf-wg=c-2\ell cS$ for an odd $c$. The top three coefficients give, modulo four,
\[
  u=w,\qquad a=m+b,\qquad \binom m2+(m-1)b=0 .
\]
Thus $a=b=\binom m2\bmod 4$.
For $m=8$ this gives $a=b=0$ modulo four. However, the coefficient
of $S^{m/2}$ in $(S-1)^m$ is twice an odd integer, since
$\binom{m}{m/2}=2\binom{m-1}{m/2-1}$ and every coefficient of
$(1+X)^{m-1}$ is odd. This is a contradiction. For $m=4$ instead,
$a=b=2$ modulo four and expansion gives $f-g=1+2S$. The coefficient of $S$ forces $\ell$ odd.
\end{proof}
\paragraph{The dyadic bound.} Assume now $p=2$ and $\nu\le10$. A first-level ball has size $m\ge6$,
but is not terminal by Lemmas~\ref{degree}--\ref{mod4}. Its child sizes
$a\ge b$ satisfy $a+b=m$, $a\ge m/2$, $m+a\le10$. These force
$m=6$, $a=3$ or $4$. For $a=3$ the cumulative sum is nine and
the node is not terminal. Its two children cannot contain three
elements if each has size at most one. For $a=4$ the cumulative sum
is ten, forcing terminality with sibling of even size two, contrary to
Lemma~\ref{mod4}. Hence $\nu\ge11$.

\section{The four larger primes}
At $p=11$ assume $C$ a unit. At the root of the tree the derivative
must vanish by the proof of Lemma~\ref{degree}, since $11>p-1$.
The two reductions are therefore $p$-th powers of distinct linear factors.
Translate and scale by a unit so that the entries of $A$ reduce
to zero and those of $B$ to one. The power sums through degree ten
remain equal by the binomial formula. Now use
\[
                     Q(X)=3X^2-2X^3 .
\]
Since $Q(0)=0$, $Q(1)=1$ and $Q'(0)=Q'(1)=0$, the two sums of
$Q$ are respectively $0$ and $11$ modulo $121$, a contradiction.
This argument uses only the first three moments once the reductions
are known.

For $p=13,17,19$ assume $C$ a unit. Let $h:\F_p\to\F_p$
be the signed multiplicity difference, represented by the unique
polynomial of degree at most $p-1$. Use $\ell_p(y)=\min(r,p-r)$ for the representative
$0\le r<p$ of $y$. Then $\sum_x\ell_p(h(x))\le22$ by the triangle
inequality for the original multiplicity counts. For $0\le k\le11$,
\[
 \sum_{x\in\F_p} x^k h(x)=-[X^{p-1-k}]h(X).
\]
Indeed $p-1+11<2(p-1)$ and the constant term sums to zero in
$\F_p$. The left side vanishes for $0\le k\le10$ and equals $-11C$
for $k=11$ by Newton's identities, with the convention $F_A-F_B=C$.
Thus $\deg h=d=p-12$ exactly. This applies the multiplicity obstruction
of Rees and Smyth directly to the reductions
\cite[Lemma 2.1]{cmsv}.
For $d=1,5,7$ one has $\gcd(d,p-1)=1$. Scaling the input makes $h$
monic and translating eliminates the degree $d-1$ term, without
changing the norm. The exhaustive finite calculation therefore ranges
over all $x^d+\sum_{k=0}^{d-2}c_k x^k$. The exact results (empty sum
when $d=1$) are
\[
\begin{array}{c|r|r}
p & \mbox{number of forms} & \mbox{minimum norm}\\\hline
13&1&42\\17&83521&30\\19&47045881&28
\end{array}
\]
For $p=13$ the sum is $2(1+\cdots+6)=42$. For $17$ and $19$
we use the published computation in \cite[Table 4.2]{caley},
also reproduced in the accompanying records.
Examples attaining the displayed minima are, respectively,
\[
x,\quad x^5+12x^3+3x,\quad
x^7+9x^5+11x^3+13x.
\]
The examples certify attainment. The lower bounds rely on exhaustion. Each minimum exceeds $22$.
For reproducibility, the finite calculation may be performed by the
following procedure. For each tuple of $d-1$ coefficients in
$\{0,\ldots,p-1\}$, sum $\min(y,p-y)$ over $x=0,\ldots,p-1$, where
$y$ is the polynomial value modulo $p$. Retain the minimum sum.
The accompanying C\# implementation uses exact integers and
nonnegative partial sums to stop noncompetitive candidates.
This establishes the local lower bounds at the four primes.

\section{Witnesses for the eight minima}
For each $p=2,3,5,7$ take $C=p^{L_p}$ and the corresponding row for $A$ below.
\[
\begin{array}{c|l}
2&0,1,2,11,12,14,16,18,19,37,39\\
3&0,7,13,21,34,35,37,48,54,77,107\\
5&43,53,55,59,76,91,147,150,164,176,192\\
7&28,38,54,57,76,113,116,129,139,175,177
\end{array}
\]
For $P=F_A-C$, the rows below give centers $r$, values
$w=v_p(P(r))$ and derivative valuations $d=v_p(P'(r))$.
They can be checked by starting with $(V,T)=(1,0)$ and replacing
$(V,T)$ by $((r-a)V,(r-a)T+V)$ for each $a$ in the indicated row.
At the end $(P(r),P'(r))=(V-C,T)$.
\[
p=2:\quad\begin{array}{r|rrrrrrrrrrr}
r & 1 & 7 & 27 & 35 & 37 & 60 & 254 & 330 & 456 & 474 & 792\\ w & 11 & 13 & 15 & 17 & 11 & 17 & 15 & 26 & 20 & 22 & 19\\ d & 5 & 6 & 7 & 7 & 5 & 7 & 7 & 9 & 9 & 9 & 9
\end{array}
\]
\[
p=3:\quad\begin{array}{r|rrrrrrrrrrr}
r & 23 & 25 & 57 & 62 & 64 & 67 & 80 & 90 & 97 & 99 & 120\\ w & 5 & 12 & 9 & 7 & 8 & 7 & 8 & 9 & 9 & 11 & 9\\ d & 2 & 4 & 4 & 3 & 3 & 3 & 3 & 4 & 4 & 4 & 4
\end{array}
\]
\[
p=5:\quad\begin{array}{r|rrrrrrrrrrr}
r & 0 & 3 & 5 & 9 & 14 & 17 & 18 & 22 & 96 & 236 & 386\\ w & 3 & 3 & 3 & 5 & 3 & 3 & 3 & 3 & 5 & 7 & 8\\ d & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 2 & 3 & 3
\end{array}
\]
\[
p=7:\quad\begin{array}{r|rrrrrrrrrrr}
r & 0 & 1 & 2 & 4 & 5 & 6 & 7 & 13 & 22 & 24 & 45\\ w & 3 & 3 & 1 & 1 & 2 & 3 & 3 & 3 & 4 & 3 & 3\\ d & 1 & 1 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 1
\end{array}
\]

In each column $w>2d$. Within each table,
$v_p(r_i-r_j)\le\min(d_i,d_j)$ for $i\ne j$. For clarity, substitute
$X=r+p^{d+1}Y$ into $P$ and divide by $p^{2d+1}$. The resulting
integral polynomial is linear modulo $p$ with unit slope $P'(r)/p^d$,
since terms of order at least two contain $p^{2d+2}$ before division.
Simple-root Hensel lifting gives a root in $r+p^{d+1}\Z_p$.
The eleven balls are disjoint, proving complete splitting with simple roots.

At $p=11,13,17,19$, take $A=\{0,\ldots,10\}$ and $C=p$.
The eleven roots modulo $p$ are distinct, so all lift.
This proves Theorem~\ref{main}.

\section{Prescribing the constant}
\begin{lemma}[A separated-root lifting bound]\label{separated}
Let $a_0,\ldots,a_{10}$ be distinct integers, and fix a prime $p$.
Put $D_i=\sum_{j\ne i}v_p(a_i-a_j)$ and
$\delta_i=\max_{j\ne i}v_p(a_i-a_j)$. If
$e=v_p(C)>D_i+\delta_i$ for every $i$, then $F_A-C$ has eleven
distinct roots in $\Z_p$.
\end{lemma}
\begin{proof}
Set $k_i=e-D_i>\delta_i$. Write
$a_i-a_j=p^{d_{ij}}u_{ij}$ with $u_{ij}$ a unit and
$d_{ij}=v_p(a_i-a_j)$. The change of variable
$X=a_i+p^{k_i}Y$ gives the polynomial identity
\[
 \frac{F_A(a_i+p^{k_i}Y)-C}{p^e}
 =Y\prod_{j\ne i}(u_{ij}+p^{k_i-d_{ij}}Y)-C/p^e .
\]
All coefficients are integral and its reduction modulo $p$ is
linear with nonzero slope $\prod_{j\ne i}\bar u_{ij}$.
Simple-root Hensel lifting gives a root in
$a_i+p^{k_i}\Z_p$. These eleven balls are pairwise disjoint since
$k_i,k_j>v_p(a_i-a_j)$, proving the claim.
\end{proof}

\paragraph{Why the strict inequality matters.}
For $A=\{0,\ldots,10\}$ the endpoint $a_0=0$ gives
$D_0=v_p(10!)$ and $\delta_0=\max_{1\le j\le10}v_p(j)$.
These are simultaneous maxima, since $i!(10-i)!$ divides $10!$.
Thus for this choice of centers the lifting lemma first applies
at the valuations in the last column:
\[
\begin{array}{c|rrrr}
p&D_0&\delta_0&L_p& D_0+\delta_0+1\\ \hline
2&8&3&11&12\\
3&4&2&6&7\\
5&2&1&3&4\\
7&1&1&2&3
\end{array}
\]
The one missing valuation at each of these primes explains the
need for the four separate witnesses in Section 4. For $p\ge11$
the centers are already distinct modulo $p$.

\begin{corollary}[Exact simultaneous local criterion]\label{prescribed}
For a nonzero integer $C$, the following conditions are equivalent.
\begin{enumerate}
\item $M\mid C$.
\item There exists a set $A$ of eleven distinct integers such that
$F_A-C$ splits completely into distinct linear factors over $\mathbb R$
and over $\Z_p$ for each $p=2,3,5,7,11,13,17,19$, and has no rational root.
\end{enumerate}
In the construction, one may require splitting at any additional
finite set of primes greater than nineteen dividing $C$. Allowing repetitions in $A$ leaves the
equivalence unchanged, since the necessity argument permits them.
\end{corollary}
\begin{proof}
Necessity is Theorem~\ref{main}, applied at each indicated prime.
For sufficiency, first consider $p=2,3,5,7$ and write $e=v_p(C)$.
When $e=L_p$, choose the standalone polynomial $P_0=F_{A_0}-p^e$
and its certified centers $r$. Fix $K>\max(e,2v_p(P'_0(r)))$
across the centers. The respective choices $K=19,9,7,3$ suffice.
The group order $(p-1)p^{K-e-1}$ is prime to eleven.
Since $C/p^e$ is a unit and
$\gcd(11,\varphi(p^{K-e}))=1$, raising to the eleventh power
permutes the unit group, even when it is noncyclic. Indeed one may take
an inverse exponent modulo the group order. Choose $u\in\Z$ with
$p\nmid u$ satisfying
$u^{11}p^e\equiv C\pmod{p^K}$. Index the witness in its displayed order. Impose the entrywise congruences
$A\equiv uA_0\pmod{p^K}$. The shifted polynomial evaluated at $ur$
satisfies the same strong Hensel inequalities, since modulo $p^K$
its value is $u^{11}P_0(r)$ and its derivative is
$u^{10}P'_0(r)$. In particular, if $d=v_p(P'_0(r))$, the
derivative valuation stays $d$ and the value remains divisible by
$p^{2d+1}$. Its exact valuation need not be preserved. Disjointness persists as multiplication by a unit
preserves valuations of center differences.

For $p=2,3,5,7$ with $e>L_p$, put
$\delta=\max_{1\le j\le10}v_p(j)$ and impose
$a_i\equiv i\pmod{p^{\delta+1}}$ for $i=0,\ldots,10$.
Then $v_p(a_i-a_j)=v_p(i-j)$, so
$D_i=v_p(i!(10-i)!)\le v_p(10!)$ and $\delta_i\le\delta$.
For these four primes the quantities $v_p(10!)+\delta$ are
$8+3,4+2,2+1,1+1$, respectively. They equal $L_p$, so $e>D_i+\delta_i$ and
Lemma~\ref{separated} applies. For each remaining prime in the
statement, impose $a_i\equiv i\pmod p$. The eleven distinct residue
roots are simple because $p\mid C$ and $p\ge11$, and therefore lift.

Use the Chinese remainder theorem independently on every entry to
satisfy the finitely many local congruences. Add multiples of the
common modulus to arrange increasing entries with all adjacent gaps
greater than $D$, where $D>2$ and $(D-1)^{10}>|C|$.
This step preserves every local congruence. At either endpoint
$a_i\pm1$, the ten other factors have absolute values greater than $D-1$
and keep their signs. Thus $F_A(a_i-1)$ and $F_A(a_i+1)$ have opposite signs and both
absolute values greater than $|C|$. Subtracting $C$ preserves signs.
Hence the eleven disjoint open intervals $(a_i-1,a_i+1)$ contain
all eleven real roots. Degree eleven forces each root to be simple. The only integer candidates are the $a_i$,
none of which is a root. Monicity excludes rational roots.
\end{proof}
In particular $C=M$ realizes all eight minima simultaneously on one
integer polynomial, with a second multiset that may differ between
completions. This gives no splitting requirement at unspecified
primes and no integer ideal pair. Finding a common integer multiset
$B$ would require $F_A-C$ to split over $\mathbb Q$, whereas the
constructed polynomial has no rational root. Irreducibility is not claimed.

\section{Formal evidence and scope}
Version 2 of \href{https://hexagonmath.org/2612.03780v1}{Hexagon 2612.03780v1} uses the \href{https://github.com/taecoshida/lean-proofs/tree/8d1852c504878a0e2e5295384e2ead429bdfee87}{Lean source snapshot \texttt{8d1852c50487}}. The cubic test in Section 3
follows the later proof at eleven. The files below distinguish
three different quantifiers.

\paragraph{Each prime separately.}
In \texttt{obstructions/AllPrimes.lean}, \texttt{eight\_minima}
gives the eight lower bounds and their attainment for multisets.
The declaration \texttt{local\_necessity} allows unrelated local
pairs, and \texttt{full\_divisor} yields the obstruction for an
integer pair. The finite checks for $17$ and $19$ in the formal
argument separate even and odd parts before testing the original
weight of the surviving polynomials. The proof above also gives
a direct enumeration. Both tests address necessity.

\paragraph{All places for one polynomial.}
For each nonzero integer $C$, \texttt{prescribed\_constant} in
\texttt{prescribed/Simultaneous.lean} gives the equivalence in
Corollary~\ref{prescribed}. The declaration \texttt{sufficiency}
also handles every additional prime above nineteen dividing $C$.
The same eleven distinct integers work at all of these places
and over the reals. The shifted polynomial has no rational root.
The declaration \texttt{common\_witness} specializes to $C=M$.
The local roots of the shifted polynomial are allowed to depend on
the place. They cannot form an integral second set in this example.

\paragraph{All centers for a lifting bound.}
Independently, \texttt{lifting/SeparatedRoots.lean} proves
\texttt{separated\_roots} for a finite injective family and
\texttt{eleven} for Lemma~\ref{separated}. The formal proof of the
simultaneous criterion takes a different route at intermediate
valuations. The lifting lemma is also verified on its own.
Run \texttt{bash verification/lifting.sh} with Lean 4.37.1 to
rebuild the three stages. These statements leave the existence
of an ideal integer pair of size eleven unresolved here.

\paragraph{Research contributions and AI assistance.}
Tae Coshida is the independent project lead (PI), setting research
direction and objectives, commissioning verification, coordinating the
research record and making dissemination decisions. OpenAI ChatGPT
research tools carried out most mathematical discovery, proof development,
formalization, computation, literature review and drafting, including a targeted
nonblind AI mathematical audit. The extent of Coshida's personal proof review has not been confirmed;
no independent human proof verification is claimed. The initial $2$-adic and
$3$-adic witnesses and a separate derivation of the two bounds were supplied
in a user-reported Claude Fable 5.2 Max blind report. Its protocol has not
been independently authenticated. Neither the AI audit nor the scoped Lean
results constitute human peer review.

No priority claim is made for the previously known symmetric dyadic
case or the six other lower bounds. The unrestricted dyadic and
triadic sharp bounds and exact simultaneous local criterion are
candidate contributions. The literature search is not exhaustive.
The full original texts of Kleiman and Rees--Smyth (cited via
\cite{cmsv}) and Bera--Nair remain unavailable in this review.
The later proofs and the revision used AI assistance. The original
audit predates these additions.

\paragraph{License.}
The original manuscript is made available under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International license}
to the extent that applicable rights are held by the contributor.
Third-party works are not relicensed.

\end{document}